\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=1.14in,top=.91in,bottom=.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Phase-preserving completion of the quantum metric at small projector distance},pdfauthor={Mark Gladden - Astra 6.3}}
\pdftrailerid{}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Tor}{\mathbb T}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\refp}{P_{\mathrm{ref}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\title{Phase-preserving completion of the quantum metric\\ at small projector distance}
\author{Mark Gladden - Astra 6.3\\[.25em]\small EQP.ai research laboratory}
\date{}

\makeatletter
\renewcommand{\maketitle}{\begingroup\centering
  {\LARGE\@title\par}\vspace{.65em}
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \endgroup\vspace{.55em}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Let a smooth rank-one projector on a closed manifold have quantum metric \(g_0\), and fix a smooth target \(G\) with \(G-g_0\) positive definite. One smooth Nash embedding of this difference gives a family in a single finite orbital space: for each \(0<\varepsilon<1/\sqrt{2}\), its metric is exactly \(G\) and its projector lies at operator-norm distance \(\varepsilon\) from the stabilized seed at every point. Tensoring with a real unit vector preserves the Berry connection, and a positive overlap multiplier preserves every defined finite Bargmann phase. Pair fidelities need not agree, but their loss is at most \(4\varepsilon^2(1-\varepsilon^2)\). Starting with a curvature-uniformized elliptic curve gives a smooth Chern-three band in at most 105 orbitals with constant metric and curvature, strictly outside the ideal-band condition. For this family a second Fourier moment diverges as the projector distance tends to zero.
\end{abstract}

\section{What can change at small distance?}
In a five-dimensional real orbital space let \(e_0\) be the first coordinate vector. For \(x,y\) of period \(2\pi\) and an integer \(n\geq3\), consider the state
\begin{equation}\label{eq:toy}
a_n(x,y)=\left(\sqrt{1-2/n^2},
   n^{-1}\cos nx,n^{-1}\sin nx,
   n^{-1}\cos ny,n^{-1}\sin ny\right).
\end{equation}
Its line approaches the constant line through \(e_0\) uniformly. Yet differentiating in the two angular directions gives orthogonal unit vectors, each perpendicular to \(a_n\). The quantum metric is the Euclidean unit matrix for every \(n\), whereas the limiting line has zero metric. The Berry connection in this real gauge vanishes throughout the sequence. This is a trivial line bundle with constant metric already built in. Our question is whether one can prescribe a \emph{variable} metric correction for a given seed, including a seed with no global frame, without disturbing its finite-loop phases.

\begin{figure}[!htb]
\centering
\includegraphics[width=.99\linewidth]{figures/integer-frequency.pdf}
\caption{One coordinate of the real torus control~\eqref{eq:toy},
$n^{-1}\cos(nx)$, on $0\le x\le \pi/2$ at common scales.
The distance is $\|a_na_n^T-e_0e_0^T\|_{\op}=\sqrt{2}/n$. The last column gives the projector's largest axial Fourier frequency, $2n$. All rows have metric $g=I$.}
\label{fig:freq}
\end{figure}

The real metric realization is classical. Nash's smooth theorem~\cite{Nash} embeds a positive metric in finite-dimensional Euclidean space, even with small image. L\^e~\cite[Thm.~5.6, corrected version]{Le} gives a finite positive probability model; its square-root coordinates have sphere metric equal to one quarter of the Fisher metric. For a \emph{fixed} radius \(\eps\), apply this to Fisher metric \(4(G-g_0)/\eps^2\), with zero statistical cubic tensor. If \(w=(\sqrt{p_j})_j\) is the resulting unit vector, \((\sqrt{1-\eps^2},\eps w)\) contributes exactly \(G-g_0\). Its overlaps lie in $[1-\eps^2,1]$ because the entries of $w$ are positive. At this radius tensoring already preserves the seed connection and polygon phases, with an explicit fidelity bound. Positivity as a mechanism for zero geometric phase is familiar in the theory of null-phase manifolds~\cite{Null}.

We choose one Nash embedding and give an explicit formula for \emph{every} radius. Its coordinate pairs specialize Nash's oscillatory pair~\cite[p.~58, Eq.~(C12)]{Nash} to constant amplitude. This yields a dimension bound, a two-point multiplier and a Fourier cost on the torus. Proximity itself also has a precedent: in sufficient dimension, D'Ambra and Loi~\cite[Thm.~1.4, Cor.~1.5, Ex.~2.3]{DL} approximate a given strictly short symplectic embedding arbitrarily closely in $C^0$ by a $C^1$ isometric symplectic embedding. Their projective example treats compact integral symplectic manifolds. They prescribe the pulled-back two-form. Here the smooth family has an exact pointwise projector distance and preserves the seed connection and every defined polygon phase.

Section~\ref{sec:main} constructs a real auxiliary line from one smooth isometric embedding of the defect. Each small circle contributes the full squared differential of one coordinate. In Section~\ref{sec:overlap} the ancillary vectors have inner product greater than $1/\sqrt{2}$ with the same unit vector, so their pairwise overlaps are positive. Section~\ref{sec:chern} applies the construction to an embedded elliptic curve. Section~\ref{sec:cost} gives a derivative bound and distinguishes the examples amenable to numerical checks from the isometric embedding invoked in the existence proof.

\section{Completion of a prescribed positive defect}\label{sec:main}
Let \(M\) be a compact smooth \(d\)-manifold without boundary, \(d\geq1\), and \(P_0:M\to\operatorname{End}(\C^N)\) a smooth field of rank-one orthogonal projectors. A normalized local frame \(u\) has \(P_0=uu^\dagger\). With the inner product conjugate linear in its first argument, our conventions are
\begin{align}
 Q_{ab}[u]&=\ip{(1-P_0)\partial_a u}{(1-P_0)\partial_b u},
 &g_{ab}[u]&=\operatorname{Re}Q_{ab}[u],\label{eq:Q}\\
 A[u]&=-\ii\,\ip{u}{\dd u}, & F_{ab}[u]&=(\dd A[u])_{ab}=2\operatorname{Im} Q_{ab}[u].\label{eq:A}
\end{align}
Under \(u\mapsto\ee^{\ii\chi}u\), \(A\) changes by \(\dd\chi\). The tensor \(Q\) and the curvature \(F\) do not change. Write \(g_0=g[P_0]\), which need not be positive definite.

\begin{thm}[Exact completion]\label{th:main}
Suppose \(G\) is a smooth metric such that \(h=G-g_0\) is positive definite on \(M\). There is a single integer \(m\le d(3d+11)/2\) and, for each \(0<\eps<1/\sqrt{2}\), a smooth rank-one projector \(P_\eps\) in \(\C^N\otimes\C^{2m+1}\) with the following properties.
\begin{enumerate}
\item \(g[P_\eps]=G\). Tensoring with a smooth unit real ancillary vector identifies the seed and completed lines and takes the seed Berry connection to the completed connection. In particular all Berry holonomies and the curvature agree.
\item For \(\refp=P_0\otimes e_0e_0^T\), one has at every point
\[
 \|P_\eps-\refp\|_{\op}=\eps,\qquad
 \|(I-2P_\eps)-(I-2\refp)\|_{\op}=2\eps .
\]
\item The completed two-point overlaps are the seed overlaps times strictly positive real numbers in \([1-2\eps^2,1]\) in corresponding local frames. Consequently the phase of every nonzero finite Bargmann invariant is preserved.
\end{enumerate}
If the seed map into projective space is an embedding, the completed map is an embedding.
\end{thm}

\paragraph{Tensoring local frames.}
For any unit vector fields \(u\) and \(a\), set \(v=u\otimes a\), \(p=aa^\dagger\), and write \(D_X u=(1-uu^\dagger)\partial_X u\) for a real tangent vector \(X\). The two terms on the right in
\begin{equation}\label{eq:prod}
 (1-vv^\dagger)\partial_X v
     = D_X u\otimes a+u\otimes(1-p)\partial_X a
\end{equation}
are orthogonal. This identity follows by decomposing each derivative along and perpendicular to its own factor. Taking inner products gives \(Q[v]=Q[u]+Q[a]\), including the imaginary part. Direct differentiation gives \(A[v]=A[u]+A[a]\). For a real unit vector \(a\), normalization gives \(a^T\dd a=0\). Thus its connection is zero and its contribution to \(Q\) is the ordinary real bilinear form \(\ip{\partial_X a}{\partial_Y a}\).

\begin{proof}[Construction and proof of Theorem~\ref{th:main}]
Apply the compact smooth isometric embedding theorem of Nash~\cite{Nash} to \((M,h)\) and fix one resulting map \(f=(f_1,\ldots,f_m):M\longrightarrow\R^m\). Its pullback of the Euclidean metric gives
\begin{equation}\label{eq:nash}
 h=\sum_{j=1}^{m}\dd f_j\otimes\dd f_j .
\end{equation}
Only scalar coordinates and this identity are used below. In particular \(f\) and \(m\) are chosen \emph{before} \(\eps\). Put \(c_\eps=\sqrt{1-\eps^2}\) and \(\theta_j=\sqrt{m}\,f_j/\eps\). Define the \(j\)-th coordinate pair of \(b_\eps\in\R^{2m}\), the real unit vector \(a_\eps\), and the completed projector by
\begin{equation}\label{eq:cap}
 b_{\eps,j}=\frac{\eps}{\sqrt{m}}\big(\cos\theta_j,\sin\theta_j\big),
 \qquad a_\eps=(c_\eps,b_\eps),\qquad P_\eps=P_0\otimes a_\eps a_\eps^T .
\end{equation}
Each pair contributes \(\eps^2/m\) to \(|b_\eps|^2\), hence \(|b_\eps|=\eps\) and \(|a_\eps|=1\). Differentiating a pair gives \((-\sin\theta_j,\cos\theta_j)\,\dd f_j\). Different pairs lie in orthogonal coordinate planes, so for real tangent vectors \(X,Y\),
\[
 \ip{\partial_X a_\eps}{\partial_Y a_\eps}
     =\sum_j\dd f_j(X)\dd f_j(Y)=h(X,Y).
\]
Equation~\eqref{eq:prod} now gives the prescribed metric. A frame \(u\) maps to \(u\otimes a_\eps\), whose connection form is precisely \(A[u]\). On intersections of frame domains these frames transform by the seed transition function. Equality of the local connection forms thus intertwines parallel transport globally, including around a noncontractible loop.

For unit vectors \(a,e\) the difference \(aa^\dagger-ee^\dagger\) vanishes off their span. In their span it has trace zero and squared Hilbert--Schmidt norm \(\Tr((aa^\dagger-ee^\dagger)^2)=2(1-|\ip{a}{e}|^2)\). For distinct lines its two nonzero eigenvalues are therefore \(\pm\sqrt{1-|\ip{a}{e}|^2}\). Taking \(e=e_0\) gives the norm \(\eps\) because \(e_0^Ta_\eps=c_\eps\). Tensoring a difference with the norm-one orthogonal projector \(P_0\) leaves its norm unchanged. The stated flat-parent distance follows by subtracting the two operators, both of which have their occupied energy at \(-1\) and their complement at \(+1\).

Finally \(\ip{a_\eps(x)}{a_\eps(y)}=c_\eps^2+b_\eps(x)^T b_\eps(y)\) is between \(1-2\eps^2\) and \(1\) since \(|b_\eps|=\eps\). Tensor factorization proves the overlap assertion. Taking the partial trace over the ancillary space recovers \(P_0\) from \(P_\eps\). If \(P_0\) is an embedding, this trace identity forces injectivity of \(P_\eps\) and injectivity of its differential. Compactness then makes the injective immersion an embedding.
\end{proof}

\section{Finite-loop phases and pair fidelities}\label{sec:overlap}
For a finite ordered list \(x_1,\ldots,x_\ell\), take \(x_{\ell+1}=x_1\), choose a normalized seed frame at each vertex, and define
\begin{equation}\label{eq:loop}
 B_0(x_1,\ldots,x_\ell)=\prod_{r=1}^{\ell}
      \ip{u(x_r)}{u(x_{r+1})}.
\end{equation}
The phase factors from the frame choices cancel cyclically. The loop need not lie in one chart, nor be traced out by small momentum steps. Its phase means \(B_0/|B_0|\), which is defined only for nonzero \(B_0\).

\begin{prop}[Finite data]\label{p:finite}
For all \(x,y\in M\), let \(K_\eps(x,y)=\Tr(P_\eps(x)P_\eps(y))\), and define \(K_0\) from \(P_0\) in the same way. Then
\begin{equation}\label{eq:fid}
 0\ \le\ K_0(x,y)-K_\eps(x,y)\
       \le\ 4\eps^2(1-\eps^2).
\end{equation}
Seed and completed polygons have the same zeros. On every polygon where the phase is defined it is exactly equal, independently of the number of vertices.
\end{prop}
\begin{proof}
In the frames of Theorem~\ref{th:main}, the multiplier for a single overlap is
\begin{equation}\label{eq:kernel}
 s_\eps(x,y)=1-\eps^2+\frac{\eps^2}{m}\sum_{j=1}^m
 \cos\left(\frac{\sqrt{m}}{\eps}\big(f_j(y)-f_j(x)\big)\right).
\end{equation}
Thus \(K_\eps=K_0 s_\eps^2\). Use \(0\le K_0\le1\) and \(0<1-2\eps^2\le s_\eps\le1\) to obtain~\eqref{eq:fid}. Multiplying the overlap identities along the closed polygon gives \(B_\eps=B_0\prod_r s_\eps(x_r,x_{r+1})\). Every multiplier is positive even for arbitrarily distant points. This proves both statements concerning \(B_\eps\).
\end{proof}

A real ancillary frame alone gives zero connection; the strict positivity of its two-point overlaps is what also rules out sign changes on finite polygons. It does not give equality of the full complex invariant. Avdoshkin and Popov~\cite{AP} describe how full three-point data encode extrinsic as well as intrinsic geometry. A pair fidelity already detects the change here through its second-order expansion near the diagonal. In local coordinates and at fixed \(\eps\),
\[
 s_\eps(x,x+q)=1-\tfrac12 h_x(q,q)+O_\eps(|q|^3).
\]
Indeed, insert \(f_j(x+q)-f_j(x)=\dd f_j(q)+O(|q|^2)\) in~\eqref{eq:kernel} and expand the cosine at zero. Uniform closeness of the values of \(s_\eps\) to \(1\) controls neither this second derivative nor a uniform scale of validity for the quadratic approximation. The positive-defect assumption in particular rules out exact preservation of every nearby fidelity: \(K_0(x,x)=1\) and \(K_0-K_\eps\) has quadratic term \(h_x(q,q)\).

\begin{figure}[!htb]
\centering
\includegraphics[width=.99\linewidth]{figures/fidelity-control.pdf}
\caption{Pair fidelity loss for a two-orbital test seed. Each row uses the first
edge of each of $80$ sampled triangles at the indicated radius $\eps$. The dot
marks the largest observed loss as a fraction of the full bar, the analytic bound
$4\eps^2(1-\eps^2)$ from~\eqref{eq:fid}. Right columns give absolute losses.
The finite sample does not establish the bound.}
\label{fig:fid}
\end{figure}

\section{A finite-orbital Chern torus}\label{sec:chern}
Write \(\Tor^2=\R^2/(L\mathbb Z)^2\) with \(L=2\pi\). In the conventions of~\eqref{eq:A} the Chern number is \(C=(2\pi)^{-1}\int_{\Tor^2} F\) in the orientation \(\dd x\wedge\dd y\). Reversing the curvature convention changes its sign. Varjas et al.~\cite[Secs.~III, VI--VII]{Varjas} showed how to flatten a nowhere-zero Berry curvature by a change of coordinates. Their no-go theorem excludes constant curvature when the ideal-flatband condition also holds. They separately asked whether both the metric and curvature could be constant for a nonzero Chern torus without that condition. It is important to detach these two questions.

\begin{lem}[Curvature coordinates]\label{l:coords}
If \(B(x,y)\) is smooth, positive and \(L\)-periodic in both arguments, write \(\bar B=L^{-2}\int_{[0,L]^2} B\). There is a diffeomorphism \(\phi\) of the torus such that \(\phi^*(B\,\dd x\wedge\dd y)=\bar B\,\dd x\wedge\dd y\).
\end{lem}
\begin{proof}
A triangular change of variables of the type used in conditional density transformations~\cite{Rosenblatt} suffices. On the covering plane let
\[
 b(x)=L^{-1}\int_0^L B(x,t)\,\dd t,\quad
 X(x)=\bar B^{-1}\int_0^x b(t)\,\dd t,\quad
 Y(x,y)=b(x)^{-1}\int_0^y B(x,t)\,\dd t .
\]
Then \(X(x+L)=X(x)+L\), \(Y(x+L,y)=Y(x,y)\), and \(Y(x,y+L)=Y(x,y)+L\). The map \(T=(X,Y)\) thus descends to the torus. It is invertible since \(X\) and, at fixed \(x\), \(Y\) are strictly increasing bijections of the real line. Its Jacobian is \((b/\bar B)(B/b)=B/\bar B>0\); hence its inverse \(\phi\) is smooth and has the required pullback.
\end{proof}

\begin{cor}[Nonideal constant metric and curvature]\label{c:chern}
There exists a smooth embedded Chern-\(3\) torus of rank-one projectors in at most \(105\) orbitals with \(F=(3/L)\,\dd x\wedge\dd y\) and \(g=\lambda(\dd x^2+\dd y^2)\) for a constant \(\lambda\) with \(\lambda^2>(3/L)^2/4\). One fixed seed of constant curvature and one fixed stabilization work at all the positive distances in Theorem~\ref{th:main}, with the same \(\lambda\).
\end{cor}
\begin{proof}
Start with the elliptic curve \(\C/(\mathbb Z+\ii\mathbb Z)\) and \(z=(x+\ii y)/L\). A complete degree-three theta system gives a holomorphic embedding \(\iota\) in \(\mathbb{CP}^{2}\), the standard degree-three elliptic normal curve; the theta-band construction is described by Mera and Ozawa~\cite{MO}. Concretely the projective coordinates are proportional to
\[
 s_j(z)=\sum_{r\in\mathbb Z}\exp\!\left[-3\pi(r+j/3)^2+
                        6\pi\ii(r+j/3)z\right],\quad j=0,1,2.
\]
All three sections are periodic under \(z\mapsto z+1\); reindexing the sum under \(z\mapsto z+\ii\) gives the same multiplier \(\exp(3\pi-6\pi\ii z)\) for each. Their Fourier modes have distinct residues modulo three, so the sections are independent. These are the degree-three multipliers of~\cite[Sec.~VI]{MO}. The scalar factors cancel in \(ss^\dagger/(s^\dagger s)\). For clarity, very ampleness follows on an elliptic curve from Riemann--Roch: a line bundle of positive degree \(k\) has \(k\) sections since its dual has none and the canonical bundle is trivial. The complete degree-three system therefore has dimensions \(3,2,1\) after imposing successively zero, one and two point conditions, with multiplicities allowed. It is base-point free, separates two points and separates tangent directions.

Its Berry curvature is positive because the pullback of the Fubini--Study form by a holomorphic immersion is positive. In our normalization the Berry form represents \(2\pi c_1(\mathcal O(1))\) on projective space: the sign is opposite to the first Chern class of the tautological line \(\mathcal O(-1)\). The restriction of \(\mathcal O(1)\) has degree three, so the mean of its curvature coefficient is \(2\pi\cdot3/L^2=3/L\). Apply Lemma~\ref{l:coords} and take \(P_0\) to be the reparametrized embedding \(\iota\circ\phi\). Its metric \(g_0\) is smooth and its curvature is now constant. The connection and loop phases subsequently preserved are those of this seed in these coordinates.

Choose \(\lambda>\max_x\lambda_{\max}(g_0(x))\), using the flat coordinate metric for the eigenvalues. Compactness makes the maximum finite and \(h=\lambda I-g_0\) is positive definite. Theorem~\ref{th:main} with \(d=2,\ N=3\) gives \(m\le17\), hence at most \(3(2\cdot17+1)=105\) orbitals. The metric and curvature have the indicated constant coefficients. For the seed, positivity of the Hermitian Gram matrix \(Q\) gives \(\det g_0\ge F_{xy}^2/4\). Since both eigenvalues of \(g_0\) are strictly below \(\lambda\) and nonnegative, \(\lambda^2>\det g_0\). Thus the determinant bound for the completed band is strict at every point. Embedding is preserved by the last assertion of the theorem.
\end{proof}

This is a smooth existence statement for a periodic flat parent Hamiltonian with finitely many orbitals per unit cell, not a table of finite-range hoppings. It neither attains ideal geometry nor contradicts the finite-band K\"ahler obstruction in~\cite{MO}. A finite mesh can check the seed or the coordinate inversion but cannot establish the required global positivity by sampling. No numerical value of \(\lambda\) or explicit Euclidean embedding of the variable defect is needed in the proof.

\begin{figure}[!htb]
\centering
\includegraphics[width=.99\linewidth]{figures/curvature-control.pdf}
\caption{Two checks on the degree-three seed. Left: sampled range and mean
of $F_{xy}$ in the original coordinates. Right: largest relative error against
$3/(2\pi)$ at six points, using centered projector differences after
reparametrization. Neither check evaluates the subsequent variable-defect
metric completion.}
\label{fig:theta}
\end{figure}

\section{The cost of keeping the metric fixed}\label{sec:cost}
The operator norm in Theorem~\ref{th:main} does not charge for rapid changes of direction. For example, \(\|\partial_x^2a_n\|=n\) in~\eqref{eq:toy}. There is a general bound for the particular family~\eqref{eq:cap} on the torus.

\begin{prop}\label{p:cost}
Let \(v\ne0\) be a fixed real coordinate direction on \(\Tor^2\), let \(p_\eps=a_\eps a_\eps^T\), and write
\(P_\eps(k)=\sum_{R\in\mathbb Z^2}\widehat P_\eps(R)\ee^{\ii R\cdot k}\).
Then pointwise \(\|\partial_v^2 p_\eps\|_\op\ge c_\eps h(v,v)/\eps\), and
\[
 \sum_{R\in\mathbb Z^2}|R\cdot v|^2\,\|\widehat P_\eps(R)\|_\op
 \ \ge\ \frac{c_\eps}{N\eps}\sup_{k\in\Tor^2}h_k(v,v).
\]
\end{prop}
\begin{proof}
The vector \(b_\eps\) in~\eqref{eq:cap} has constant norm \(\eps\) and derivative norm squared \(h(v,v)\). Twice differentiating \(\ip{b_\eps}{b_\eps}=\eps^2\) yields \(\ip{b_\eps}{\partial_v^2 b_\eps}=-h(v,v)\), whence \(|\partial_v^2 b_\eps|\ge h(v,v)/\eps\). The component of \((\partial_v^2p_\eps)e_0\) orthogonal to \(e_0\) is \(c_\eps\partial_v^2 b_\eps\). Partial trace over the seed space gives \(p_\eps=\Tr_{\C^N}P_\eps\); its operator norm as a map is at most \(N\), by summing its \(N\) diagonal compressions. Finally each smooth periodic projector has absolutely convergent twice-differentiated Fourier series. Taking norms termwise bounds \(\sup_k\|\partial_v^2P_\eps(k)\|_\op\) from above by the displayed sum.
\end{proof}
The Fourier moment therefore diverges as \(\eps\) tends to zero with positive defect fixed. Individual smooth parents have rapidly decaying Fourier coefficients, but no uniform exponentially weighted norm follows, nor is such a norm possible for this family. This is a statement about the constructed projectors, not a lower bound on every conceivable realization.

\paragraph{Checks on examples.}
For the torus control~\eqref{eq:toy} (Figure~\ref{fig:freq}), differentiation gives \(g=I\) exactly; at \(n=4,16,64\) the projector distance is \(\sqrt{2}/n\) and frequencies of \(a_na_n^T\) reach \(2n\) along a coordinate axis. A symbolic two-coordinate check of~\eqref{eq:cap} gives zero normalization, connection and metric residuals. On a \(45\times45\) mesh the degree-three theta seed has plaquette Chern sum \(3\) to numerical precision. At six interior points (Figure~\ref{fig:theta}) the relative curvature error, evaluated by centered finite differences of the reparametrized projector, is below \(10^{-7}\). For a separate two-orbital test seed, \(80\) sampled triangles at each of \(\eps=0.4,0.1,0.025\) obey~\eqref{eq:fid} (Figure~\ref{fig:fid}); the phase differences for the tested products with \(|B_0|>10^{-10}\) are below \(10^{-12}\) radians. These tests do not compute a variable-defect Nash embedding or a complete hopping Hamiltonian.

\paragraph{Antecedents of the construction.}
The circle pairs in~\eqref{eq:cap}, before the constant coordinate is added, are the rescaled universal cover of the toral Clifford embedding described by Gromov~\cite[Sec.~1.1, example before 1.1.A]{Gromov}. The projective tensor product is the classical K\"ahler-isometric Segre embedding~\cite[Sec.~0]{CK}; adding a complementary metric by a Cartesian product also has a Euclidean precedent~\cite[p.~3]{GG}. L\^e's earlier metric-only construction already combined a Nash map, a flat torus and a Clifford embedding~\cite[proof of Prop.~5.1]{Le03}. Applying the corrected compact theorem~\cite[Thm.~5.6]{Le} to a fixed flat torus rather than separately at each radius gives a single spherical model to use at every radius. This is a deduction from L\^e's theorem, not a quantum completion theorem stated there.

In band geometry, Wang and Simon~\cite[App.~C, final example]{WS} tensor a continuum Landau-level state with a real sine/cosine pair. They compute the resulting cosine multiplier of the overlap; it need not be positive. Their example does not prescribe a variable metric correction in a finite orbital space. For the torus seed, Moser's volume-form theorem~\cite{Moser} underlies curvature flattening, and Tischler~\cite[Thm.~B and the following remark]{Tischler} realizes an integral symplectic form on a closed manifold by a projective embedding in sufficiently large dimension. This last result concerns the two-form, not simultaneous prescription of the metric. The orbital ceiling here uses Nash's Euclidean dimension estimate, not an optimal band dimension; G\"unther's refinement~\cite[p.~1142, corollary to Thm.~3]{Gunther} concerns the Euclidean embedding step.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}